\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The characteristic function of a convex set is invertible for convolution in the plane, but generically not in higher dimensions},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\supp}{supp}

\title{The characteristic function of a convex set\\ is invertible for convolution in the plane,\\ but generically not in higher dimensions}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let \(K\subset\RR^n\) be a compact convex set with interior points. Is there for every \(f\in C^\infty(\RR^n)\) a function \(u\in C^\infty(\RR^n)\) whose integral over \(x-K\) is \(f(x)\) for all \(x\)? By a theorem of Ehrenpreis and H\"ormander this means that the characteristic function of \(K\) is invertible, that is, that its Fourier transform is not too small near any frequency. In the plane this is true for every \(K\), with explicit lower bounds, and there is a fundamental solution of finite order. For \(n\ge3\) the answer is no for most convex sets in the sense of Baire, and it can be no even if the boundary is of class \(C^\infty\). It is yes if the boundary is of class \(C^\infty\) and of finite type. If the boundary has positive curvature, then we determine the smoothness that is needed. For \(n\ge4\) the class \(C^{(n+1)/2}\) is enough, and there are sets with a boundary of positive curvature and of class \(C^s\) for all \(s<\frac{n+1}2\) for which the answer is no. For \(n=3\) it is enough that the second derivatives have a modulus of continuity \(o(1/\log\frac1t)\), and \(O(1/\log\frac1t)\) is not enough. In the examples the boundary oscillates near one point in such a way that the main term of the Fourier transform is cancelled in a whole ball around each of a sequence of frequencies. Berenstein and Dostal (1973, 1975) had the answer yes for polyhedra and for smooth boundaries of positive curvature, and they asked how much smoothness is needed.
\end{abstract}

\section{Introduction}

\subsection{The question}

Let \(K\subset\RR^n\), \(n\ge2\), be a compact convex set with interior points, and let \(\mu=1_K\) be its characteristic function. For \(u\in C^\infty(\RR^n)\) the convolution \((\mu*u)(x)\) is the integral of \(u\) over the set \(x-K\). When has the equation
\begin{equation}\label{e:equation}
\mu*u=f
\end{equation}
a solution \(u\) for every \(f\)? Ehrenpreis \cite{Ehr60} and H\"ormander \cite{Hor62} answered this question for every distribution \(\mu\) with compact support in terms of its Fourier transform, which in our case is \(\hat\mu(\zeta)=\int_Ke^{-i\langle x,\zeta\rangle}\,dx\), \(\zeta\in\CC^n\). The distribution \(\mu\) is called \emph{invertible} if there is a number \(A>0\) with
\begin{equation}\label{e:slowly}
\sup\bigl\{|\hat\mu(\zeta)|:\zeta\in\CC^n,\ |\zeta-\xi|<A\log(2+|\xi|)\bigr\}>(A+|\xi|)^{-A}\qquad(\xi\in\RR^n) .
\end{equation}
It is the same to ask that for every \(a>0\) there is an \(A>0\) with
\begin{equation}\label{e:realslowly}
\sup\bigl\{|\hat\mu(\xi+\eta)|:\eta\in\RR^n,\ |\eta|<a\log(2+|\xi|)\bigr\}>(A+|\xi|)^{-A}\qquad(\xi\in\RR^n)
\end{equation}
\cite[Theorem~16.3.10]{HorII}. If \(\mu\) is invertible, then \eqref{e:equation} has a solution \(u\in C^\infty(\RR^n)\) for every \(f\in C^\infty(\RR^n)\) and a solution \(u\in\cD'(\RR^n)\) for every \(f\in\cD'(\RR^n)\). If \(\mu\) is not invertible, then there is a test function \(f\in C_c^\infty(\RR^n)\) for which \eqref{e:equation} has no solution \(u\in\cD'(\RR^n)\), and there is a continuous function \(w\) with compact support that is \(C^\infty\) outside of one point, but not \(C^\infty\), such that \(\mu*w\in C^\infty(\RR^n)\) \cite[Theorems~16.3.9, 16.5.1, 16.5.7 and Corollary~16.5.19]{HorII}.

\subsection{Results}

In the plane the characteristic functions of all convex sets are invertible. In the following theorem \(|K|\) is the area of \(K\), and for a unit vector \(\theta\) we write \(b=b(\theta)\) for the maximum of \(\langle\,\cdot\,,\theta\rangle\) on \(K\) and \(L=L(\theta)\) for the width of \(K\) in the direction \(\theta\), that is, \(L(\theta)=b(\theta)+b(-\theta)\).

\begin{theorem}\label{t:plane}
Let \(K\subset\RR^2\) be a compact convex set with interior points, and let \(\mu\) be its characteristic function.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a number \(t_0\) such that for all unit vectors \(\theta\)
\[
|\hat\mu(z\theta)|\ge|K|\,L^{-2}\,|z|^{-2}\,e^{b\sigma}\qquad(z=t+i\sigma,\ t\ge t_0,\ \sigma\ge\tfrac4L\log t) .
\]
\item For every unit vector \(\theta\) and every \(t\in\RR\) there is a number \(x\) among \(t-\frac1L\), \(t\), \(t+\frac1L\), \(t+\frac2L\) with
\[
x^2\,|\hat\mu(x\theta)|\ge\frac{|K|}{30\,L^2} .
\]
\end{enumerate}
In particular \(\mu\) is invertible, and it has a fundamental solution of finite order.
\end{theorem}

In more variables the smoothness of the boundary matters. For \(s=k+\beta\) with an integer \(k\ge1\) and \(0<\beta\le1\) we say that a hypersurface is of class \(C^s\) if it is locally the graph of a \(C^k\) function whose derivatives of order \(k\) are H\"older continuous with the exponent \(\beta\), which means Lipschitz continuous for \(\beta=1\). So for integers \(s\) this condition is weaker than the usual one. A hypersurface of class \(C^2\) has positive curvature if all its principal curvatures are positive.

\begin{theorem}\label{t:smooth}
Let \(K\subset\RR^n\) be a compact convex set with interior points whose boundary \(S\) is of class \(C^2\) in the usual sense and has positive curvature. In each of the following cases the characteristic function of \(K\) is invertible.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(n\ge4\), and \(S\) is of class \(C^{(n+1)/2}\).
\item \(n=3\), and \(S\) is locally the graph of functions whose second derivatives have a modulus of continuity \(\omega\) with \(\omega(t)\log\frac1t\to0\) for \(t\to0\).
\end{enumerate}
\end{theorem}

Both conditions are sharp.

\begin{theorem}\label{t:example}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every \(n\ge4\) there is a compact convex set \(K\subset\RR^n\) with interior points whose characteristic function is not invertible and whose boundary has positive curvature, is of class \(C^s\) for all \(s<\frac{n+1}2\), and is \(C^\infty\) outside of two points.
\item There is a compact convex set \(K\subset\RR^3\) with interior points whose characteristic function is not invertible and whose boundary has positive curvature, is \(C^\infty\) outside of two points, and is locally the graph of functions whose second derivatives have a modulus of continuity \(O(1/\log\frac1t)\).
\end{enumerate}
\end{theorem}

The sets in Theorem~\ref{t:example} are no exceptions. The compact convex sets in \(\RR^n\) with interior points form an open subset of a complete metric space, if we use the metric of Hausdorff.

\begin{theorem}\label{t:most}
Let \(n\ge3\). In the space of all compact convex sets in \(\RR^n\) with interior points the sets whose characteristic function is invertible form a set of first category.
\end{theorem}

If the curvature may vanish, then even a boundary of class \(C^\infty\) is not enough. A hypersurface \(S\) of class \(C^\infty\) is of \emph{finite type} if every tangent line of \(S\) has a contact of finite order with \(S\). The boundary of a compact convex set has this property if it is real analytic, because otherwise it would contain a whole line.

\begin{theorem}\label{t:type}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(K\subset\RR^n\), \(n\ge2\), be a compact convex set with interior points whose boundary is of class \(C^\infty\) and of finite type, and let \(\mu\) be its characteristic function. Then there are numbers \(A,c>0\) with
\[
\sup\bigl\{|\hat\mu(\xi+\eta)|:\eta\in\RR^n,\ |\eta|\le1\bigr\}\ge c\,(1+|\xi|)^{-A}\qquad(\xi\in\RR^n) .
\]
So \(\mu\) is invertible, and it has a fundamental solution of finite order.
\item For every \(n\ge3\) there is a compact convex set \(K\subset\RR^n\) with interior points whose characteristic function is not invertible and whose boundary is of class \(C^\infty\) and has positive curvature outside of two points.
\end{enumerate}
\end{theorem}

\subsection{What was known}

Berenstein and Dostal studied this question in several papers. In \cite{BeDo73} they consider the class \(\mathcal R\) of all distributions \(\mu\) with compact support that satisfy the following stronger condition: there are numbers \(r,A,C>0\) such that near every \(\zeta\in\CC^n\), at a distance of at most \(r\), there is a \(\zeta'\in\CC^n\) with \(|\hat\mu(\zeta')|\ge C(1+|\re\zeta|)^{-A}e^{H(\im\zeta)}\), where \(H\) is the supporting function of \(\supp\mu\). They asked whether the characteristic function of every compact convex set belongs to \(\mathcal R\) \cite[p.~70]{BeDo73}. They could prove this for polyhedra, see also \cite{BeDo73a} and \cite[p.~688]{BeDo74}, and they showed that it is not true if the boundary is of class \(C^\infty\) and has positive curvature \cite{BeDo74,BeDo75}. But in this case the surface measure is still invertible by the asymptotic formula of stationary phase \cite[p.~244]{BeDo75}, and the same proof applies to the characteristic function; see also \cite[Theorem~16.3.20 and p.~360]{HorII}. They write that for their asymptotic formula a boundary of class \(C^\nu\) with \(\nu=\bigl[\frac{n+1}2\bigr]+3\) is enough, and that it seems to be an open question whether similar results hold for smaller \(\nu\) \cite[p.~242]{BeDo75}. For the invertibility Theorems~\ref{t:smooth} and~\ref{t:example} answer this question.

Okada and Yamane \cite{OkYa24} gave sufficient conditions for the invertibility of radial functions; they write that slow decrease ``is not easy to grasp'' and that more examples would help. For upper bounds of \(\hat\mu\) and for its mean values there is a large literature, see \cite{Ran69,Sve71,BNW88,Pod04} and the works cited there. Lower bounds are known for the integral of \(|\hat\mu(t\theta)|^2\) over the intervals \(\alpha T\le t\le\beta T\) with fixed numbers \(\alpha<\beta\): for all convex sets in the plane they are due to Podkorytov and to Brandolini and Travaglini \cite[Section~3]{BrTr22}, and for boundaries of finite type to Brandolini, Colzani and Travaglini \cite{BCT26}. For the invertibility one needs a lower bound at the distance \(O(\log T)\) from every frequency. Recently Fan and Liu \cite[Theorem~1.3]{FaLi26} proved a lower bound at every frequency for convex surfaces of class \(C^\infty\) and of finite type, if at most one principal curvature vanishes at each point. We have not found a lower bound near every frequency for all convex sets in the plane, nor an example of a convex set with interior points whose characteristic function is not invertible.

\subsection{The ideas}

Let \(r(s)\), \(0\le s\le L\), be the \((n-1)\)-dimensional volume of the set of all \(x\in K\) with \(\langle x,\theta\rangle=b-s\). Then
\begin{equation}\label{e:section}
e^{ibz}\,\hat\mu(z\theta)=\int_0^Lr(s)\,e^{izs}\,ds\qquad(z\in\CC) .
\end{equation}
By the theorem of Brunn and Minkowski \(r^{1/(n-1)}\) is concave. For \(n=2\) the function \(r\) itself is concave. So it is a superposition of tent functions with positive weights, and for a suitable combination of exponentials the integrals over all tent functions have real parts of the same sign. This proves Theorem~\ref{t:plane}.

For \(n\ge3\) positive curvature gives \(r(s)\sim cs^{(n-1)/2}\) for \(s\to0\), and this leads to a main term of the size \(T^{-(n+1)/2}\) in \eqref{e:section} for \(z=T\to\infty\). If the boundary is of class \(C^{(n+1)/2}\), then an oscillation of \(r\) with the frequency \(T\) gives a term of the same size at most, and close to the point with the normal \(\theta\) it is smaller than the main term. For \(n=3\) all dyadic distances from this point between \(T^{-1/2}\) and \(1\) can contribute equally; there are about \(\log T\) of them, and this is the reason for the logarithm. With less smoothness an oscillation can cancel the main term. For Theorem~\ref{t:example} this is not enough, since \eqref{e:slowly} speaks about a whole ball of frequencies, whose radius grows. We construct a surface of revolution whose profile oscillates in such a way that the main term and all its moments up to a high order are cancelled at the same time. These are finitely many equations, which we solve with Brouwer's theorem.

An oscillation of a surface of class \(C^\infty\) with a high frequency is very small. So it can cancel the main term only near a point at which the surface is almost flat. This is possible if the boundary has a contact of infinite order with its tangent plane at some point. If it is of finite type, then a sequence of frequencies for which the Fourier transform is too small would give in the limit, after suitable linear changes of variables, a convex polynomial \(Q\) such that the integrals of \(pe^{iQ}\) vanish for all polynomials \(p\), and this is not possible.

\medskip
What is taken from the literature is credited at its place. Where the other results come from is told in Section~\ref{s:origin}.

\section{The plane}

In this section we prove Theorem~\ref{t:plane}. We fix \(\theta\) and write \(r\) as in \eqref{e:section}. The function \(r\ge0\) is concave on \([0,L]\), and \(\int_0^Lr\,ds=|K|\). So
\begin{equation}\label{e:tents}
r(s)=r(0)\Bigl(1-\frac sL\Bigr)+r(L)\,\frac sL+\int_{(0,L)}k_y(s)\,(-dr'(y)),\qquad k_y(s)=\tfrac1L\min\bigl(s(L-y),y(L-s)\bigr),
\end{equation}
where \(-dr'\) is a positive measure on \((0,L)\). For \(W\in C^2([0,L])\) and for \(f(s)=1-\frac sL\), \(f(s)=\frac sL\) and \(f=k_y\), two partial integrations show that the number \(-\int_0^LfW''\,ds\) is equal to
\begin{equation}\label{e:tentvalues}
\begin{split}
W'(0)+\tfrac1L\bigl(W(0)-W(L)\bigr),&\qquad-W'(L)+\tfrac1L\bigl(W(L)-W(0)\bigr)\\
\text{and}\qquad&W(y)-\bigl(1-\tfrac yL\bigr)W(0)-\tfrac yLW(L) ,
\end{split}
\end{equation}
respectively. If \(c>0\) and the real parts of these numbers are at most \(-c\int_0^Lf\,ds\) in all three cases, then we get from \eqref{e:tents}
\begin{equation}\label{e:sign}
\re\Bigl(-\int_0^LrW''\,ds\Bigr)\le-c\,|K| .
\end{equation}

\begin{proof}[Proof of \textup{(a)}]
Let \(W(s)=e^{izs}\) with \(z=t+i\sigma\) and \(\sigma\ge\frac4L\log t\). Then \(-\int_0^LrW''\,ds=z^2e^{ibz}\hat\mu(z\theta)\), and we have to show that we can take \(c=L^{-2}\) for \(t\ge t_0\). The numbers \(\eps=e^{-\sigma L/2}\le t^{-2}\) and \(L|z|\eps\) tend to \(0\) for \(t\to\infty\), uniformly in \(\theta\) and \(\sigma\), because the widths \(L(\theta)\) lie between two positive numbers. We have \(W(0)=1\), \(|W(L)|=\eps^2\) and \(|W'(L)|=|z|\eps^2\). So the real parts of the first two numbers in \eqref{e:tentvalues} are at most \(-\sigma+\frac2L\) and \(|z|\eps^2-\frac1L(1-\eps^2)\), and for large \(t\) this is at most \(-\frac1{2L}=-L^{-2}\int_0^Lf\,ds\).

Let \(f=k_y\), so that \(\int_0^Lf\,ds=\frac12y(L-y)\). If \(y\le\frac L2\), then \(e^{-\sigma y}\le1-\frac{2y}L(1-\eps)\) by convexity, and the real part of the third number is at most
\[
-\frac{2y}L(1-\eps)+\frac yL(1+\eps^2)=-\frac yL(1-2\eps-\eps^2)\le-\frac y{2L}\le-\frac{y(L-y)}{2L^2} .
\]
If \(y\ge\frac L2\), then \(|W(y)-W(L)|\le(L-y)\,|z|\,\eps\), and since the third number is \(W(y)-W(L)+(1-\frac yL)(W(L)-1)\), its real part is at most
\[
-\frac{L-y}L\,\bigl(1-\eps^2-L|z|\eps\bigr)\le-\frac{L-y}{2L}\le-\frac{y(L-y)}{2L^2} .
\]
So \eqref{e:sign} is true with \(c=L^{-2}\), and \(|z|^2e^{-b\sigma}|\hat\mu(z\theta)|\ge L^{-2}|K|\).
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
Let \(q=\frac1L\), \(E(s)=(e^{iqs}-1)/(e^{iqL}-1)\), and let \(W(s)=e^{its}P(s)\) with
\[
P(s)=\bigl(1+(e^{-itL}-1)\,E(s)\bigr)\bigl(1-4\sin\tfrac{qs}2\,\sin\tfrac{q(L-s)}2\bigr) .
\]
The second factor is \(1+2\cos\frac{qL}2-2\cos(qs-\frac{qL}2)\). Hence \(W(s)=\sum_xc_xe^{ixs}\), where \(x\) runs through the four numbers in (b), and
\[
\sum_x|c_x|\le5\Bigl(1+\frac4{|e^{iqL}-1|}\Bigr)=5\Bigl(1+\frac2{\sin\frac12}\Bigr)\le30 .
\]
We have \(W(0)=W(L)=1\). Let \(Q=\sin\frac{qs}4\,\sin\frac{q(L-s)}4\) with \(0\le s\le L\). Then
\[
|1-E(s)|+|E(s)|=\frac{\sin\frac{q(L-s)}2+\sin\frac{qs}2}{\sin\frac{qL}2}=\frac{\cos\frac{q(L-2s)}4}{\cos\frac{qL}4}=1+\frac{2Q}{\cos\frac{qL}4}\le1+3Q ,
\]
and the product of the two sines in the second factor of \(P\) is \(4Q\cos\frac{qs}4\cos\frac{q(L-s)}4\), where the two cosines have at least the product \(\cos\frac{qL}4=\cos\frac14>\frac{15}{16}\). So the second factor is between \(0\) and \(1-15Q\), and we get
\[
\re W(s)\le|P(s)|\le(1+3Q)(1-15Q)\le1-12Q\le1-\tfrac12q^2s(L-s)\qquad(0\le s\le L) ,
\]
with equality for \(s=0\) and \(s=L\). It follows that \(\re W'(0)\le-\frac12q^2L\), \(\re W'(L)\ge\frac12q^2L\), and that the real parts of the three numbers in \eqref{e:tentvalues} are at most \(-q^2\int_0^Lf\,ds\). So by \eqref{e:sign} the real part of \(-\int_0^LrW''\,ds\) is at most \(-q^2|K|\). By \eqref{e:section} this integral is equal to \(\sum_xc_x\,x^2e^{ibx}\hat\mu(x\theta)\), and (b) follows.
\end{proof}

By (b) there is a \(c>0\) such that for every \(\xi\in\RR^2\) there is an \(\eta\in\RR^2\) with \(|\eta|\le\frac2L\) and \(|\hat\mu(\xi+\eta)|\ge c\,(1+|\xi|)^{-2}\). So \eqref{e:realslowly} is true for large \(|\xi|\), and for bounded \(\xi\) it is true with a large \(A\), because \(\hat\mu\) does not vanish identically in any ball. The widths have a positive lower bound, and so \(\frac2L\) has a bound that does not depend on \(\xi\). So \(\hat\mu\) is very slowly decreasing in the sense of \cite[Definition~16.5.25]{HorII}, and by \cite[Theorem~16.5.26]{HorII} there is a distribution \(E\) of finite order on \(\RR^2\) with \(\mu*E=\delta\). Since the radius \(\frac2L\) is bounded, there is even such an \(E\) that is a finite sum of derivatives of functions of at most exponential growth, by a theorem of Sznajder and Zielezny, see \cite[Theorem~2]{Gru79}. This completes the proof of Theorem~\ref{t:plane}.

\section{Smooth boundaries}

\subsection{Reduction to one point}\label{s:reduction}

Let \(K\subset\RR^n\), \(n\ge3\), and its boundary \(S\) be as in Theorem~\ref{t:smooth}, and let \(d=n-1\). For a unit vector \(\theta\) let \(x_\theta\) be the point of \(S\) with the exterior normal \(\theta\). Because of the positive curvature there is only one such point, and it depends continuously on \(\theta\). There are numbers \(\varrho_0,c_0,C_0>0\) that do not depend on \(\theta\) such that near \(x_\theta\) the surface is the set of all points \(x_\theta+y-h(y)\theta\) with \(y\in\theta^\perp\), \(|y|<2\varrho_0\), where \(h=h_\theta\) is a function of class \(C^2\) with \(h(0)=0\), \(h'(0)=0\) and
\begin{equation}\label{e:curvature}
c_0|v|^2\le\langle h''(y)v,v\rangle\le C_0|v|^2\qquad(v\in\theta^\perp,\ |y|<2\varrho_0) .
\end{equation}
It follows that \(\langle h'(y),y\rangle\ge c_0|y|^2\) and \(h(y)\ge\frac12c_0|y|^2\). We identify \(\theta^\perp\) with \(\RR^d\). In the two cases of Theorem~\ref{t:smooth} the functions \(h_\theta\) satisfy the condition on the smoothness uniformly in \(\theta\). We fix a function \(a\in C_c^\infty(\RR^d)\) with \(0\le a\le1\), \(a(y)=1\) for \(|y|\le\frac12\) and \(a(y)=0\) for \(|y|\ge1\).

Let \(\nu\) be the exterior normal of \(S\). By the divergence theorem \(-iz\,\hat\mu(z\theta)=\int_S\langle\nu,\theta\rangle\,e^{-iz\langle x,\theta\rangle}\,dS\) for \(z\in\CC\), and near \(x_\theta\) we have \(\langle\nu,\theta\rangle\,dS=dy\). Hence
\begin{equation}\label{e:reduction}
\bigl|iz\,e^{ibz}\,\hat\mu(z\theta)+J(z)\bigr|\le|S|\,e^{-c_\varrho\im z},\qquad J(z)=\int a(y/\varrho)\,e^{izh(y)}\,dy\qquad(\im z\ge0)
\end{equation}
for \(0<\varrho\le\varrho_0\), where \(|S|\) is the area of \(S\) and \(c_\varrho>0\) is a lower bound for \(b(\theta)-\langle x,\theta\rangle\), for all \(\theta\) and all \(x\in S\) outside of the part near \(x_\theta\) with \(|y|<\frac12\varrho\).

\begin{proposition}\label{p:main}
In the situation of Theorem~\textup{\ref{t:smooth}} there are numbers \(\varrho\in(0,\varrho_0]\), \(c>0\) and \(T_0\) with
\[
|J(z)|\ge c\,|z|^{-d/2}\qquad(\re z\ge T_0,\ 0\le\im z\le\re z)
\]
for all unit vectors \(\theta\).
\end{proposition}

\begin{proof}[Proof of Theorem~\textup{\ref{t:smooth}}]
We may assume that \(0\in K\), so that \(b\ge0\). Let \(\xi=T\theta\) with \(T>0\), \(A_0=n/c_\varrho\) and \(z=T+iA_0\log T\). For large \(T\) Proposition~\ref{p:main} and \eqref{e:reduction} give
\[
|z\,\hat\mu(z\theta)|\ge|J(z)|-|S|\,T^{-n}\ge\tfrac12c\,|z|^{-d/2} .
\]
Since \(|z\theta-\xi|=A_0\log T\), this is \eqref{e:slowly} for large \(|\xi|\), if \(A\) is large. For bounded \(\xi\) it is true for large \(A\), because \(\hat\mu\) does not vanish identically in any ball.
\end{proof}

\subsection{Oscillatory integrals with phases of limited smoothness}

\begin{lemma}\label{l:nonstationary}
Let \(\psi\in C_c^\infty(\RR^d)\), \(s\ge2\) and \(C_*\ge1\), and let \(M\) be a positive integer. There is a constant \(C\) with the following property. Let \(N\ge1\), \(0\le\kappa\le C_*\), and let \(g\) and \(g_0\) be real functions in a neighbourhood of \(\supp\psi\) such that \(g_0\) is smooth and in this neighbourhood
\[
\begin{split}
g\ge0,\qquad|g-g_0|&\le C_*\kappa N^{-s},\qquad|\nabla g_0|\ge C_*^{-1},\\
|\partial^\alpha g_0|&\le C_*\quad(1\le|\alpha|\le s),\qquad|\partial^\alpha g_0|\le C_*\kappa N^{|\alpha|-s}\quad(s<|\alpha|\le M+1) .
\end{split}
\]
Then
\[
\Bigl|\int\psi\,e^{i\zeta g}\,dw\Bigr|\le C\,\bigl(N^{-M}+\kappa N^{1-s}\bigr)\qquad(\zeta\in\CC,\ |\zeta|=N,\ \im\zeta\ge0) .
\]
If \(\zeta\) is real, then the condition \(g\ge0\) is not needed. If moreover \(|g|\le C_*\) and \(|\nabla g-\nabla g_0|\le C_*\kappa N^{1-s}\), and if \(\psi_1\in C^\infty(\RR^{d+1})\), then the same estimate is true with \(\psi(w)\psi_1(w,g(w))\) and with \(\psi(w)\psi_1(w,g(w))\,\partial_jg(w)\) in place of \(\psi(w)\), where \(C\) depends also on \(\psi_1\).
\end{lemma}

\begin{proof}
We have \(|e^{i\zeta g}|\le1\) and \(N|g-g_0|\le C_*^2\), since \(s\ge1\). So \(|e^{i\zeta g}-e^{i\zeta g_0}|\le C\kappa N^{1-s}\), and we can replace \(g\) by \(g_0\) in the integral. The function \(e^{i\zeta g_0}\) is bounded. For \(\Lambda=(i\zeta)^{-1}|\nabla g_0|^{-2}\langle\nabla g_0,\nabla\rangle\) we have \(\Lambda e^{i\zeta g_0}=e^{i\zeta g_0}\), and \(M\) partial integrations give the integral of \(e^{i\zeta g_0}\) times \(\zeta^{-M}\) times a sum of terms of the form
\[
\partial^{\alpha_0}\psi\cdot Z(\nabla g_0)\cdot\partial^{\alpha_1}g_0\cdots\partial^{\alpha_p}g_0,\qquad|\alpha_i|\ge2\ (i\ge1),\qquad|\alpha_0|+\sum_{i\ge1}(|\alpha_i|-1)=M ,
\]
where \(Z\) is smooth outside of \(0\). If \(|\alpha_i|\le s\) for all \(i\ge1\), then such a term is bounded, and its contribution is \(O(N^{-M})\). Otherwise let \(P\ge1\) be the number of all \(i\) with \(|\alpha_i|>s\). For these \(i\) the sum of the numbers \(|\alpha_i|-s\) is at most \(M-P(s-1)\). So the term is \(O(\kappa^PN^{M-P(s-1)})\), and its contribution is \(O(\kappa^PN^{-P(s-1)})=O(\kappa N^{1-s})\).

For the last statement we replace \(\psi_1(w,g)\) by \(\psi_1(w,g_0)\) and \(\partial_jg\) by \(\partial_jg_0\), which changes the integral by \(O(\kappa N^{1-s})\). Then the derivatives of \(\psi_1(w,g_0)\) and of \(\partial_jg_0\) give further factors \(\partial^\alpha g_0\) in the terms. For each factor \(\partial^\alpha g_0\) in a term at least \(|\alpha|-1\) of the \(M\) derivatives have been used. So the same count is possible.
\end{proof}

\begin{lemma}\label{l:mollify}
Let \(h\) be a real \(C^2\) function for \(|y|<2\varrho_0\) in \(\RR^d\) with \(h(0)=0\), \(h'(0)=0\) and \eqref{e:curvature}. For \(0<\lambda\le\varrho_0\) let \(h_\lambda(w)=\lambda^{-2}h(\lambda w)\). Let the support of \(\psi\in C_c^\infty(\RR^d)\) be contained in \(\{\frac14\le|w|\le1\}\), and let \(M\) be a positive integer. There are constants \(C_*\) and \(N_0\), independent of \(\lambda\), such that for every \(N\ge N_0\) the function \(g=h_\lambda\) satisfies all hypotheses of Lemma~\textup{\ref{l:nonstationary}} with a function \(g_0\) and
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\kappa=\lambda^{s-2}\), if \(h\) is of class \(C^s\) with \(s=k+\beta>2\), \(k\ge2\), \(0<\beta\le1\);
\item \(s=2\) and \(\kappa=\omega(\lambda/N)\), if \(h''\) has the modulus of continuity \(\omega\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(k=2\) in (b). Let \(\phi\) be a test function with support in the ball \(|x|<\frac18\) such that \(\int\phi\,dx=1\) and \(\int x^\alpha\phi\,dx=0\) for \(0<|\alpha|\le k\), and let \(g_0(w)=\int h_\lambda(w-x/N)\,\phi(x)\,dx\). We have \(\partial^\alpha h_\lambda(w)=\lambda^{|\alpha|-2}(\partial^\alpha h)(\lambda w)\). So for \(|w|\le\frac98\) the derivatives of \(h_\lambda\) up to the order \(k\) are bounded, and the oscillation of the derivatives of order \(k\) on balls of the radius \(1/N\) is \(O(\lambda^{s-2}N^{-\beta})\) in case (a) and \(O(\omega(\lambda/N))\) in case (b), and in both cases this is \(O(\kappa N^{k-s})\). Taylor's formula of order \(k\) at \(w\) gives \(|\partial^\alpha(h_\lambda-g_0)|=O(\kappa N^{|\alpha|-s})\) for \(|\alpha|\le1\). The derivatives of \(g_0\) up to the order \(k\) are bounded. For \(|\alpha|>k\) we write \(\partial^\alpha=\partial^{\alpha'}\partial^{\alpha''}\) with \(|\alpha''|=k\). Since \(\int\partial^{\alpha'}\phi\,dx=0\), we get
\[
\partial^\alpha g_0(w)=N^{|\alpha'|}\int\bigl(\partial^{\alpha''}h_\lambda(w-x/N)-\partial^{\alpha''}h_\lambda(w)\bigr)\,(\partial^{\alpha'}\phi)(x)\,dx=O\bigl(\kappa N^{|\alpha|-s}\bigr) .
\]
For \(|\alpha|=s=k+1\) this is bounded. Finally \(|\nabla h_\lambda(w)|\ge c_0|w|\ge\frac14c_0\) on the support of \(\psi\), and \(|\nabla g_0-\nabla h_\lambda|=O(1/N)\).
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{p:main}}]
Let \(q(y)=\frac12\langle h''(0)y,y\rangle\). By the theorem on stationary phase \cite[Theorem~7.7.5]{HorI}, which allows the complex phase functions \(\frac z{|z|}q\), we have for \(\im z\ge0\), \(|z|\ge1\)
\begin{equation}\label{e:gauss}
\int a(y/\varrho)\,e^{izq(y)}\,dy=(2\pi)^{d/2}\,(\det h''(0))^{-1/2}\,(-iz)^{-d/2}+O(|z|^{-d/2-1}) .
\end{equation}
Here and in the following all constants are independent of \(\theta\). The constant in the last term depends on \(\varrho\), all others do not. So it is enough to show that the difference
\[
D=\int a(y/\varrho)\,\bigl(e^{izh(y)}-e^{izq(y)}\bigr)\,dy
\]
is smaller than \(\delta|z|^{-d/2}\) with a given \(\delta>0\), if \(\varrho\) is chosen suitably and \(|z|\) is large. Let \(B\ge1\) be a large number and \(\psi(w)=a(w)-a(2w)\). Then
\[
a(y/\varrho)=\sum_\lambda\psi(y/\lambda)+a(2y/\lambda_0) ,
\]
where \(\lambda\) runs through the numbers \(2^{-j}\varrho\ge B|z|^{-1/2}\), \(j\ge0\), and \(\lambda_0\) is the smallest of them. The last function vanishes for \(|y|\ge B|z|^{-1/2}\). There \(|h(y)-q(y)|\le o(1)\,|y|^2\) for \(|z|\to\infty\), since \(h''\) is continuous. So this function gives a contribution \(o(|z|^{-d/2})\) to \(D\), for every fixed \(B\).

With \(y=\lambda w\), \(\zeta=\lambda^2z\) and \(N=|\zeta|\ge B^2\) we have
\[
\int\psi(y/\lambda)\,e^{izh(y)}\,dy=\lambda^d\int\psi(w)\,e^{i\zeta h_\lambda(w)}\,dw ,
\]
and the same with \(q\), where \(q_\lambda=q\). If \(B^2\ge N_0\), then Lemmas~\ref{l:nonstationary} and~\ref{l:mollify} with \(M=d\) show that the sum over \(\lambda\) gives at most
\[
C\sum_\lambda\lambda^dN^{-d}+C\sum_\lambda\lambda^d\kappa N^{1-s} .
\]
The first sum is \(|z|^{-d}\sum\lambda^{-d}\le C|z|^{-d/2}B^{-d}\).

In case (a) we have \(d\ge3\) and \(s=\frac{n+1}2=1+\frac d2>2\), \(\kappa=\lambda^{s-2}\), and the second sum is
\[
|z|^{1-s}\sum_\lambda\lambda^{d-s}=|z|^{-d/2}\sum_\lambda\lambda^{d/2-1}\le C\,|z|^{-d/2}\,\varrho^{d/2-1} .
\]
We choose first \(B\) large and \(\varrho\) small, and then \(|z|\) large.

In case (b) we have \(d=s=2\) and \(\kappa=\omega(\lambda/N)\) with \(\lambda/N=1/(\lambda|z|)\le|z|^{-1/2}\). There are at most \(C\log|z|\) numbers \(\lambda\). So the second sum is at most
\[
|z|^{-1}\sum_\lambda\omega(\lambda/N)\le C\,|z|^{-1}\,\omega\bigl(|z|^{-1/2}\bigr)\log|z|=o(|z|^{-1}) . \qedhere
\]
\end{proof}

\begin{remark}\label{r:finiteorder}
Suppose that \(S\) is of class \(C^s\) with some \(s>\frac{n+1}2\) and has positive curvature, or that we are in case (b) of Theorem~\ref{t:smooth}. Then \(D=o(|z|^{-d/2})\) for \emph{every} \(\varrho\), because in the first case the second sum is at most \(C\,|z|^{1-s}\bigl(1+\log|z|+|z|^{(s-d)/2}\bigr)=o(|z|^{-d/2})\). We cover the part of \(S\) outside of neighbourhoods of \(x_\theta\) and \(x_{-\theta}\) by finitely many graphs over hyperplanes \(e^\perp\), where \(e\) is a unit vector with \(\langle e,\theta\rangle\ge c'>0\). Let \(g(y)\), \(y\in e^\perp\), be the value of \(\langle x,\theta\rangle\) at the point \(x\) of such a graph over \(y\). Since \(\theta\) is not a normal there, we have \(\nabla g\ne0\), and \(\langle\nu,\theta\rangle\,dS\) is a linear combination of \(dy\) and of the \(\partial_jg\,dy\). We divide this part of \(S\) with a partition of unity. Its functions are smooth functions of \(x\in\RR^n\), and so they are smooth functions of \(y\) and \(g(y)\). So the last part of Lemma~\ref{l:nonstationary}, with \(g_0\) as in Lemma~\ref{l:mollify} for \(\lambda=1\), shows that this part of \(S\) contributes \(o(T^{-d/2})\) for real \(z=T\to\infty\). Hence
\[
T^{(n+1)/2}\,|\hat\mu(T\theta)|=\bigl|\beta_+-\beta_-\,e^{i(TL(\theta)-\pi(n-1)/2)}\bigr|+o(1)\qquad(T\to\infty)
\]
uniformly in \(\theta\), where \(\beta_\pm=(2\pi)^{(n-1)/2}\kappa_\pm^{-1/2}\) and \(\kappa_\pm\) is the Gauss curvature of \(S\) at \(x_{\pm\theta}\). In every interval of the length \(2\pi/L(\theta)\) there is a \(T\) for which the first term on the right is \(\beta_++\beta_-\). So \(\hat\mu\) is very slowly decreasing, and as in the plane there is a fundamental solution of finite order.

The proof of case (b) also shows that it is enough if \(\omega(t)\log\frac1t\le c\) for small \(t\), where \(c>0\) depends only on \(c_0\) and \(C_0\).
\end{remark}

\section{The examples}

\subsection{One ring}

Let \(d\ge2\) be an integer, and let \(\chi\in C^\infty(\RR)\) with \(\chi(t)=1\) for \(t\le4\) and \(\chi(t)=0\) for \(t\ge5\). We fix a real function \(\varphi\ne0\) in \(C_c^\infty((2,3))\).

\begin{lemma}\label{l:ring}
Let \(N\) be a positive integer. For every sufficiently large \(\tau\) there is a real function \(H\in C^\infty((0,\infty))\) with
\begin{equation}\label{e:moments}
\int_0^\infty\chi(t)\,e^{i\tau H(t)}\,H(t)^m\,t^{k+\frac d2-1}\,dt=0\qquad(m,k\ge0,\ m+k\le N)
\end{equation}
and \(H(t)=t+\tau^{-1/2}\varphi(t)+g(t)\), where \(g\) has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(d\ge3\), then \(g\in C_c^\infty((1,4))\) and \(|g^{(j)}|\le C_j\tau^{j-1-d/2}\) for \(j\ge0\), where \(C_j\) does not depend on \(\tau\).
\item If \(d=2\), then \(g\in C_c^\infty((\tau^{-1/2},4))\) and \(|g^{(j)}(t)|\le C\tau^{j-2}/(t\log\tau)\) for \(0\le j\le3\), where \(C\) depends neither on \(\tau\) nor on \(N\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(\kappa=\tau^{-1/2}\), \(H_0=t+\kappa\varphi\) and \(E_{la}(t)=\varphi(t)^l\,t^{a+\frac d2-1}\), where \(l\) and \(a\) are nonnegative integers with \(l+a\le N\). These functions are linearly independent on \((1,4)\). For otherwise there is a polynomial \(Q\ne0\) in two variables with \(Q(t,\varphi(t))=0\) for \(1<t<4\). We write \(Q(t,v)=v^pQ_1(t,v)\) with \(Q_1(t,0)\ne0\) for some \(t\). Then \(Q_1(t,\varphi(t))=0\) at all points with \(\varphi(t)\ne0\), and so \(|Q_1(t,0)|\le C|\varphi(t)|\) there. At the left end point of \(\supp\varphi\) the function \(\varphi\) vanishes to infinite order, and the polynomial \(Q_1(t,0)\) does not. This is a contradiction. Hence there are functions \(G_{la}\in C_c^\infty((1,4))\) such that \(\int G_{la}E_{l'a'}\,dt\) is \(1\) for \((l',a')=(l,a)\) and \(0\) for the other pairs.

Let \(i^{d/2}=e^{i\pi d/4}\). We need a function \(G_*\in C_c^\infty((0,4))\) with
\begin{equation}\label{e:gstar}
\int G_*E_{00}\,dt=2i\,\Gamma(\tfrac d2)\,i^{d/2},\qquad\int G_*E_{la}\,dt=0\quad((l,a)\ne(0,0)) .
\end{equation}
For \(d\ge3\) let \(G_*=2i\,\Gamma(\frac d2)\,i^{d/2}G_{00}\). For \(d=2\) the first number is \(-2\), and we spread \(G_*\) over many scales. Let \(\Psi\ge0\) be a function in \(C_c^\infty((-\frac12,-\frac14))\) with \(\int\Psi\,dv=1\), and let
\[
G_0(t)=-\frac2{t\log\tau}\,\Psi\Bigl(\frac{\log t}{\log\tau}\Bigr),\qquad G_*=G_0-\sum_{a=1}^NG_{0a}\int G_0\,t^a\,dt .
\]
The substitution \(v=\log t/\log\tau\) shows that \(\int G_0\,dt=-2\). The support of \(G_0\) is contained in \((\tau^{-1/2},\tau^{-1/4})\), and \(\varphi=0\) there. So \eqref{e:gstar} is true. We have \(t^{j+1}|G_0^{(j)}(t)|\le C_j/\log\tau\), and the integrals in the sum are \(O(\tau^{-1/4})\).

For complex vectors \(c=(c_{la})\) with \(|c|\le\tau^{-1/8}\) let
\[
G=G_*+\sum_{l,a}c_{la}G_{la},\qquad g=\tau^{-1-\frac d2}\re\bigl(e^{-i\tau H_0}G\bigr),\qquad H=H_0+g ,
\]
\[
F_{la}(c)=\kappa^{-l}\,\tau^{d/2}\int_0^\infty\chi\,e^{i\tau H}\,(H-t)^l\,t^{a+\frac d2-1}\,dt .
\]
For large \(\tau\) we have for \(d\ge3\) bounds for all derivatives of \(G\) that do not depend on \(\tau\) and \(c\), and for \(d=2\)
\begin{equation}\label{e:gbound}
t^{j+1}|G^{(j)}(t)|\le C/\log\tau\qquad(\tau^{-1/2}<t<4,\ 0\le j\le3) ,
\end{equation}
where \(C\) does not depend on \(N\) either. For \(j>3\) this is true with constants that depend on \(j\) and \(N\). Each derivative of \(e^{-i\tau H_0}\) gives a factor \(O(\tau)\), and for \(d=2\) each derivative of \(G\) gives a factor \(O(1/t)=O(\tau)\). This proves (a) and (b).

\emph{We show that \(F_{la}(c)=\frac i2c_{la}+R_{la}(c)\) with \(|R_{la}(c)|\le C\tau^{-1/2}\), where \(C\) does not depend on \(\tau\) and \(c\).} First, \(\int|G|\,t^{\frac d2-1}\,dt\) is bounded and \(|g|=O(\kappa)\). So if we replace \((H-t)^l=(\kappa\varphi+g)^l\) by \((\kappa\varphi)^l\), then \(F_{la}(c)\) changes by at most
\[
C\,\tau^{d/2}\,\kappa^{-1}\int|g|\,t^{\frac d2-1}\,dt\le C\,\tau^{-1}\kappa^{-1}=C\,\tau^{-1/2} .
\]
Next we replace \(e^{i\tau H}=e^{i\tau H_0}e^{i\tau g}\) by \(e^{i\tau H_0}(1+i\tau g)\). The error is at most
\[
C\,\tau^{d/2}\int\tau^2g^2\,t^{\frac d2-1}\,dt\le C\,\tau^{-d/2}\int|G|^2\,t^{\frac d2-1}\,dt\le C\,\tau^{-1/2} ,
\]
because for \(d=2\) the last integral is \(O(\tau^{1/2})\) by \eqref{e:gbound}. So up to \(O(\tau^{-1/2})\) the number \(F_{la}(c)\) is the sum of
\[
\tau^{d/2}\int_0^\infty\chi\,e^{i\tau H_0}E_{la}\,dt\qquad\text{and}\qquad i\,\tau^{\frac d2+1}\int e^{i\tau H_0}\,g\,E_{la}\,dt=\frac i2\int\bigl(G+e^{2i\tau H_0}\,\overline G\bigr)E_{la}\,dt .
\]
In the first integral we take \(H_0(t)\) as a new variable. Near \(t=0\) it is equal to \(t\). So the first number is \(O(\tau^{-1})\) for \(l\ge1\), and for \(l=0\) it is \(\Gamma(a+\frac d2)\,i^{a+\frac d2}\,\tau^{-a}+O(\tau^{-1})\). In the second number the term with \(e^{2i\tau H_0}\) is \(O(\tau^{-1/2})\), as a partial integration shows. The rest is \(\frac i2c_{la}\) for \((l,a)\ne(0,0)\) and \(-\Gamma(\frac d2)\,i^{d/2}+\frac i2c_{00}\) for \((l,a)=(0,0)\). This proves the assertion.

The functions \(R_{la}\) are continuous. For large \(\tau\) the map \(c\mapsto2iR(c)\) maps the ball \(|c|\le\tau^{-1/8}\) into itself, and by Brouwer's theorem it has a fixed point \(c\). Then \(F_{la}(c)=0\) for all \(l,a\). Since \(H^m\) is a linear combination of the functions \((H-t)^l\,t^{m-l}\), \(0\le l\le m\), we get \eqref{e:moments}.
\end{proof}

\subsection{The sets}

Let \(n\ge3\), \(d=n-1\), and let \(\theta\) be the last unit vector of the basis of \(\RR^n\). We write \(x=(x',x_n)\). Let \(K_0\subset\RR^n\) be a compact convex set with a smooth boundary of positive curvature that is invariant under rotations around the \(x_n\)-axis and under the reflection \(x_n\mapsto-x_n\), and suppose that for \(|x'|<\varrho_1\) its boundary consists of the points with \(x_n=\pm(1-\frac12|x'|^2)\). For example, \(K_0\) can be the set of all \(x\) with \(|x_n|\le u(\frac12|x'|^2)\), where \(u\) is a decreasing concave function with \(u(t)=1-t\) for small \(t\) whose square is smooth and has a simple zero at the right end point of its interval.

We choose numbers \(1<T_1<T_2<\cdots\) one after the other, each of them sufficiently large in comparison with \(n\), \(K_0\) and the earlier ones. The finitely many conditions on \(T_j\) are named when we need them. Let
\[
\gamma_j=\frac1{4d+j},\qquad\eps_j=T_j^{-\gamma_j},\qquad\tau_j=T_j\eps_j^2=T_j^{1-2\gamma_j}\ge T_j^{1/2},\qquad N_j\ge\frac{2(j+1)}{\gamma_j} ,
\]
where \(N_j\) is an integer that depends only on \(j\) and \(d\). Let \(H_j\) be the function in Lemma~\ref{l:ring} for \(N=N_j\) and \(\tau=\tau_j\), and let \(P_j(t)=H_j(t)-t\). We define
\[
h_j(t)=t+\sum_{i\le j}\eps_i^2\,P_i(t/\eps_i^2),\qquad h(t)=t+\sum_{i\ge1}\eps_i^2\,P_i(t/\eps_i^2)\qquad(t>0) .
\]
The \(i\)-th term vanishes outside of the interval \((\eps_i^2\tau_i^{-1/2},4\eps_i^2)\). If \(T_{j+1}\) is large, then \(5\eps_{j+1}^2<\eps_j^2\tau_j^{-1/2}\). So these intervals are disjoint, and
\begin{equation}\label{e:local}
h_j(t)=\eps_j^2\,H_j(t/\eps_j^2)\quad(0<t\le5\eps_j^2),\qquad h(t)=h_{j-1}(t)\quad(t\ge4\eps_j^2) .
\end{equation}
Let \(f(x)=h(\frac12|x|^2)\) for \(x\in\RR^d\), \(x\ne0\), and \(f(0)=0\). We get \(K\) from \(K_0\), if we replace \(\frac12|x'|^2\) by \(f(x')\) in the equation of the boundary for \(|x'|<\varrho_1\).

\begin{lemma}\label{l:regular}
If the numbers \(T_j\) are chosen large enough, then \(K\) is a compact convex set whose boundary has positive curvature and is \(C^\infty\) outside of \(\pm\theta\). For \(d\ge3\) the boundary is of class \(C^s\) for all \(s<1+\frac d2\). For \(d=2\) the second derivatives of \(f\) have a modulus of continuity \(O(1/\log\frac1t)\).
\end{lemma}

\begin{proof}
We have \(f(x)=\frac12|x|^2+\sum_jp_j(x)\) with \(p_j(x)=\eps_j^2Q_j(x/\eps_j)\) and \(Q_j(y)=P_j(\frac12|y|^2)\). The supports of the functions \(p_j\) are disjoint, and they accumulate only at \(0\).

Let \(d\ge3\) and \(2\le s<1+\frac d2\). By Lemma~\ref{l:ring}(a) and interpolation between integers
\[
\|Q_j\|_{C^s}\le C_j\bigl(\tau_j^{-1/2}+\tau_j^{s-1-d/2}\bigr),\qquad\|p_j\|_{C^s}\le\eps_j^{2-s}\,\|Q_j\|_{C^s} ,
\]
where \(C_j\) does not depend on \(T_j\). Let \(\delta=1+\frac d2-s\). Then \(\|p_j\|_{C^s}\le C_j(T_j^{-e}+T_j^{-e'})\) with
\[
e=\tfrac12(1-2\gamma_j)-\gamma_j(s-2)\ge\tfrac12-\tfrac12\gamma_jd\ge\tfrac14,\qquad e'=(1-2\gamma_j)\,\delta-\gamma_j(s-2)\ge\tfrac12\delta-\tfrac12\gamma_jd .
\]
If \(\delta\ge2\gamma_jd\), then \(e'\ge\frac12\gamma_jd\). So if \(T_j\) is large, then \(\|p_j\|_{C^s}\le2^{-j-5}\) for all \(s\) with \(2\le s\le1+\frac d2-2\gamma_jd\). Since \(\gamma_j\to0\), the series \(\sum p_j\) converges in \(C^s\) for every \(s<1+\frac d2\).

Let \(d=2\). For \(t=\frac12|x|^2/\eps_j^2\) the second derivatives of \(p_j\) at \(x\) are at most \(|P_j'(t)|+2t|P_j''(t)|\), and the third ones are at most \(C\eps_j^{-1}\bigl(t^{1/2}|P_j''(t)|+t^{3/2}|P_j'''(t)|\bigr)\). On the support of \(P_j\) we have \(\tau_j^{-1/2}<t<4\). So by Lemma~\ref{l:ring}(b)
\[
|D^2p_j|\le\frac C{\log\tau_j}\le\frac{2C}{\log T_j},\qquad|D^3p_j|\le C\,\eps_j^{-1}\tau_j\le C\,T_j
\]
with a constant \(C\) that does not depend on \(j\). Hence \(f\in C^2(\RR^2)\). Let \(x,x'\in\RR^2\) and \(v=|x-x'|<\frac14\). At most two of the differences \(|D^2p_j(x)-D^2p_j(x')|\) are not \(0\). If \(v\ge T_j^{-2}\), then such a difference is at most \(4C/\log T_j\le8C/\log\frac1v\). If \(v<T_j^{-2}\), then it is at most \(CT_jv\le Cv^{1/2}\). This proves the statement on the modulus of continuity.

In both cases the eigenvalues of \(D^2f\) are between \(\frac12\) and \(\frac32\), if the \(T_j\) are large. So the new surface has positive curvature everywhere, and it bounds a compact convex set.
\end{proof}

\subsection{The Fourier transform}

Theorem~\ref{t:example} follows from Lemma~\ref{l:regular} and the next proposition, because the condition \eqref{e:realslowly} with \(a=1\) is violated for \(\xi=T_j\theta\) and large \(j\).

\begin{proposition}\label{p:small}
If the numbers \(T_j\) are chosen large enough, then the characteristic function \(\mu\) of \(K\) satisfies
\[
|\hat\mu(T_j\theta+\eta)|\le T_j^{-j}\qquad(\eta\in\RR^n,\ |\eta|\le2\log T_j,\ j\ge2) .
\]
\end{proposition}

\begin{proof}
Let \(\xi=T_j\theta+\eta\) with \(|\eta|\le2\log T_j\). By the divergence theorem \(-i\xi_n\hat\mu(\xi)=\int_S\nu_n\,e^{-i\langle x,\xi\rangle}\,dS\). We divide this integral with a partition of unity that depends only on \(K_0\). In the part of \(S\) where \(x'\) is not near \(0\) the surface \(S\) is the boundary of \(K_0\), if \(T_1\) is large, and \(\theta\) is not a normal there. So this part gives \(O(|\xi|^{-M})\) for every \(M\), with constants that do not depend on the numbers \(T_j\). Near \(\theta\) and near \(-\theta\) we have \(\nu_n\,dS=\pm dx'\). Since \(f\) is an even function, these parts give \(e^{-i\xi_n}I(\xi)\) and \(-e^{i\xi_n}\,\overline{I(\xi)}\) with
\[
I(\xi)=\int_{\RR^d}a(x)\,e^{i\xi_nf(x)-i\langle x,\xi'\rangle}\,dx ,
\]
where \(a\in C_c^\infty(\RR^d)\) is now a radially symmetric function with support in the ball \(|x|<\varrho_1\) and with \(a=1\) near \(0\). So it is enough to show that \(|I(\xi)|\le T_j^{-j}\), if \(T_j\) and then \(T_{j+1}\) are large enough.

Let \(\chi_j(x)=\chi(\frac12|x|^2/\eps_j^2)\). On the support of \(1-\chi_j\) we have \(\frac12|x|^2\ge4\eps_j^2\), and by \eqref{e:local} \(f(x)=f_{j-1}(x)=h_{j-1}(\frac12|x|^2)\). This is a smooth function that does not depend on \(T_j\), and \(|\nabla f_{j-1}(x)|\ge\frac12|x|\ge\eps_j\). Since \(T_j\eps_j\) is much larger than \(|\eta|\), the gradient of the phase \(\xi_nf_{j-1}(x)-\langle x,\xi'\rangle\) has at least the length \(\frac12T_j\eps_j\) there. Its derivatives of higher order are \(O(T_j)\), and the derivatives of \(a(1-\chi_j)\) of order \(m\) are \(O(\eps_j^{-m})\). So in the integral with \(a(1-\chi_j)\) every partial integration gives a factor \(O((T_j\eps_j^2)^{-1})=O(T_j^{-1/2})\), and after \(2j+2\) of them we see that this integral is smaller than \(\frac13T_j^{-j}\), if \(T_j\) is large.

Now we consider the integral with \(a\chi_j=\chi_j\). The functions \(f\) and \(f_j\) are equal for \(\frac12|x|^2\ge4\eps_{j+1}^2\). So if we replace \(f\) by \(f_j\), then the error is \(O(\eps_{j+1}^d)\), and this is smaller than \(\frac13T_j^{-j}\), if \(T_{j+1}\) is large. On the support of \(\chi_j\) we have \(f_j(x)=\eps_j^2H_j(\frac12|x|^2/\eps_j^2)\) by \eqref{e:local}. With \(x=\eps_jy\) and \(t=\frac12|y|^2\) we get
\[
\eps_j^d\int\chi(t)\,e^{i\tau_jH_j(t)}\,e^{iU}\,dy,\qquad U=\eps_j^2\eta_nH_j(t)-\eps_j\langle y,\eta'\rangle .
\]
On the support \(U\) is real and \(|U|\le C\eps_j\log T_j\le T_j^{-\gamma_j/2}\), if \(T_j\) is large. We replace \(e^{iU}\) by its Taylor polynomial of degree \(N_j\). The error is \(O(T_j^{-\gamma_jN_j/2})=O(T_j^{-j-1})\). The polynomial is a linear combination of the functions \(H_j(t)^m\langle y,\eta'\rangle^l\) with \(m+l\le N_j\). The mean value of \(\langle y,\eta'\rangle^l\) over the sphere \(|y|^2=2t\) is \(0\) if \(l\) is odd, and a constant multiple of \(t^{l/2}\) if \(l\) is even. Since \(dy\) is in polar coordinates a constant multiple of \(t^{\frac d2-1}\,dt\,d\omega\), the integrals of all terms are multiples of integrals in \eqref{e:moments} for \(N=N_j\), and they vanish. So this part is smaller than \(\frac13T_j^{-j}\) too.
\end{proof}

\subsection{Most convex sets}

\begin{proof}[Proof of Theorem~\textup{\ref{t:most}}]
We write \(\mu_K\) for the characteristic function of \(K\). For a positive integer \(j\) let \(O_j\) be the set of all \(K\) for which there is a \(\xi\in\RR^n\) with \(|\xi|>j\) and
\[
|\hat\mu_K(\xi+\eta)|<|\xi|^{-j}\qquad(\eta\in\RR^n,\ |\eta|\le j\log|\xi|) .
\]
The set \(O_j\) is open, because \(|\hat\mu_K-\hat\mu_{K'}|\) is at most the volume of the symmetric difference of \(K\) and \(K'\). If \(K\) belongs to all \(O_j\), then \eqref{e:realslowly} with \(a=1\) is not true for any \(A\), and \(\mu_K\) is not invertible. Conversely, if \(\mu_K\) is not invertible, then \eqref{e:slowly} is not true for any \(A\). Since \(\hat\mu_K\) does not vanish identically in any ball, the points \(\xi\) at which it is not true tend to \(\infty\) for \(A\to\infty\), and so \(K\) belongs to all \(O_j\). Hence we have to show that the sets \(K\) for which \(\mu_K\) is not invertible are dense.

The sets with a boundary of class \(C^\infty\) and positive curvature are dense. Let \(K\) be such a set, let \(\theta\) be a unit vector, and let \(h_{\pm\theta}\) be the functions in Section~\ref{s:reduction}. We put \(q_\pm(y)=\frac12\langle h_{\pm\theta}''(0)y,y\rangle\) and replace \(h_{\pm\theta}(y)\) by \(h_{\pm\theta}(y)+a(y/\sigma)(q_\pm(y)-h_{\pm\theta}(y))\) with a small \(\sigma>0\). This changes the second derivatives by \(O(\sigma)\). So we may assume that \(h_{\pm\theta}=q_\pm\) near \(0\). Now we replace \(q_\pm(y)\) by \(h(q_\pm(y))\) near \(0\), where \(h\) is the function in \eqref{e:local}. After linear changes of variables in \(\theta^\perp\) we are for each of the two points \(x_{\pm\theta}\) in the situation of Lemma~\ref{l:regular} and Proposition~\ref{p:small}, and the numbers \(T_j\) can be chosen for both points at the same time. If they are large, we get a compact convex set \(K'\) as close to \(K\) as we want, and \(|\hat\mu_{K'}(T_j\theta+\eta)|\le T_j^{-j}\) for \(|\eta|\le2\log T_j\) and large \(j\). So \(\mu_{K'}\) is not invertible.
\end{proof}

\section{Boundaries of class \texorpdfstring{\(C^\infty\)}{C-infinity}}

In this section we prove Theorem~\ref{t:type}. Again let \(d=n-1\), and let \(a\) be the function in Section~\ref{s:reduction}.

\subsection{Finite type: normal forms}

Let \(K\) be as in Theorem~\ref{t:type}(a), and let \(S\) be its boundary. It contains no line segment. So for every unit vector \(\theta\) there is only one point \(x_\theta\) of \(S\) with the exterior normal \(\theta\), it depends continuously on \(\theta\), and near \(x_\theta\) the surface is as in Section~\ref{s:reduction} the set of all points \(x_\theta+y-h(y)\theta\) with \(y\in\theta^\perp\), \(|y|<2\varrho_0\). Now \(h=h_\theta\) is a convex function of class \(C^\infty\) with \(h(0)=0\) and \(h'(0)=0\). The number \(\varrho_0\) and the bounds for the derivatives of \(h_\theta\) do not depend on \(\theta\). The same is true for all constants in the following. We identify \(\theta^\perp\) with \(\RR^d\), and \(|A|\) is the norm of a linear map \(A\).

All norms on the space of polynomials in one variable of degree at most \(m\) are equivalent. So there is a number \(C_m\) with
\begin{equation}\label{e:norms}
\sum_{k\le m}|a_k|\,t^k\le C_m\sup_{[0,t]}|q|\qquad\text{for }q(t)=\sum_{k\le m}a_kt^k\text{ and }t>0 .
\end{equation}
Since \(S\) is compact and of finite type, there are an integer \(m\ge2\) and a number \(c_1>0\) such that for all unit vectors \(\theta\) and \(\omega\in\theta^\perp\) one of the numbers \(|\partial_\omega^kh_\theta(0)|\) with \(2\le k\le m\) is at least \(c_1\). The function \(h_\theta(t\omega)\) increases for \(t\ge0\). If we apply \eqref{e:norms} to its Taylor polynomial of degree \(m\), then we get a number \(c_2>0\) with
\begin{equation}\label{e:type}
c_2|y|^m\le h_\theta(y)\le C|y|^2\qquad(|y|\le\varrho_0) .
\end{equation}

\begin{lemma}\label{l:caps}
There are numbers \(s_0,c_3>0\) and \(R\), and for every unit vector \(\theta\) and \(0<s\le s_0\) there is a linear bijection \(A_{\theta,s}\) of \(\RR^d\), such that the following statements are true for \(H(v)=s^{-1}h_\theta(A_{\theta,s}v)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(|A_{\theta,s}|\le Cs^{1/m}\), \(|A_{\theta,s}^{-1}|\le Cs^{-1/2}\), and \(|A_{\theta,s}^{-1}A_{\theta,s'}|\le Cs'/s\) for \(s\le s'\le s_0\).
\item \(H(v)\ge8\) for \(|v|\ge R\), and every derivative of \(H\) has for \(|v|\le R\) a bound that does not depend on \(\theta\) and \(s\).
\item If \(s_j\to0\), then a subsequence of the functions \(H_j(v)=s_j^{-1}h_{\theta_j}(A_{\theta_j,s_j}v)\) converges with all derivatives, uniformly on every compact set, to a convex polynomial \(Q\) of degree at most \(m\) with \(Q(0)=0\), \(Q'(0)=0\) and \(Q(v)\ge c_3|v|^2\) for \(|v|\ge R\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(B_s\) be the set of all \(y\) with \(|y|\le\varrho_0\), \(h_\theta(y)\le s\) and \(h_\theta(-y)\le s\). It is a compact convex set with \(B_s=-B_s\). By \eqref{e:type} it contains the ball \(|y|\le C^{-1}s^{1/2}\) and for small \(s\) it is contained in the ball \(|y|\le Cs^{1/m}\). By the theorem of John there is a linear bijection \(A=A_{\theta,s}\) with \(A(U)\subset B_s\subset\sqrt d\,A(U)\), where \(U\) is the closed unit ball. This gives the first two estimates in (a). Since \(h_\theta(y/\lambda)\le h_\theta(y)/\lambda\) for \(\lambda\ge1\), we have \(B_{s'}\subset\frac{s'}sB_s\), and this gives the third one.

Let \(p\) be the Taylor polynomial of degree \(m\) of \(h_\theta\) at \(0\), and let \(Q_s(v)=s^{-1}p(Av)\). On every compact set all derivatives of \(H-Q_s\) are \(O(s^{-1}|A|^{m+1})=O(s^{1/m})\). Since \(0\le H\le1\) in \(U\), the coefficients of \(Q_s\) are bounded. So for every \(R\) the derivatives of \(H\) are bounded for \(|v|\le R\), if \(s\) is small enough, and there is a subsequence as in (c). Its limit \(Q\) is convex, and \(Q\ge0\), \(Q(0)=0\), \(Q'(0)=0\). If \(|v|>\sqrt d\), then \(Av\notin B_s\), and so one of the numbers \(H(v)\), \(H(-v)\) is larger than \(1\). Hence one of the numbers \(Q(v)\), \(Q(-v)\) is at least \(1\) for \(|v|\ge\sqrt d\).

Let \(q(t)=Q(t\omega)=\sum a_kt^k\) with a unit vector \(\omega\). Then \(a_0=a_1=0\), and \(q\) increases for \(t\ge0\) and decreases for \(t\le0\). So \eqref{e:norms} gives \(\sum|a_k|t^k\le C_mq(t)\) for \(t\ge0\). It follows that \(q(-t)\le C_mq(t)\), and therefore \(q(\sqrt d)\ge1/C_m\), and that \(\lambda^2q(t)\le C_mq(\lambda t)\) for \(\lambda\ge1\). So \(Q(v)\ge c_3|v|^2\) for \(|v|\ge\sqrt d\), where \(c_3\) depends only on \(m\) and \(d\). We choose \(R\ge\sqrt d\) with \(c_3R^2\ge16\). If \(s_0\) is small, then \(H\ge8\) for \(|v|=R\), for otherwise there would be a sequence that contradicts (c). Since \(H\) is convex and \(H(0)=0\), it follows that \(H(v)\ge8\) for \(|v|\ge R\).
\end{proof}

\begin{lemma}\label{l:limits}
Let \(k\ge0\) be an integer and \(p\) a polynomial on \(\RR^d\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a constant \(C\) with
\[
\Bigl|\int a(y/\varrho_0)\,p(y)\,h_\theta(y)^k\,e^{\pm iTh_\theta(y)}\,dy\Bigr|\le CT^{-k}\qquad(T\ge1)
\]
for all \(\theta\). It can be chosen for all polynomials \(p\) of a given degree with coefficients of modulus at most \(1\) at the same time.
\item Let \(T_j\to\infty\) and \(A_j=A_{\theta_j,1/T_j}\), let \(H_j(v)=T_jh_{\theta_j}(A_jv)\) converge to \(Q\) as in Lemma~\textup{\ref{l:caps}(c)}, and let \(L_j\) be numbers between two positive bounds. Then
\[
\int a(A_jv/\varrho_0)\,p(v)\,\Bigl(1-\frac{H_j(v)}{T_jL_j}\Bigr)^{\!k}\,e^{iH_j(v)}\,dv\ \longrightarrow\ \lim_{\eps\to+0}\int p(v)\,e^{(i-\eps)Q(v)}\,dv .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(\chi_0\in C^\infty(\RR)\) with \(\chi_0(t)=1\) for \(t\le1\) and \(\chi_0(t)=0\) for \(t\ge2\), and let \(\chi_l(t)=\chi_0(2^{-l}t)-\chi_0(2^{1-l}t)\) for \(l\ge1\). For \(t\ge0\) the sum of all \(\chi_l(t)\) is \(1\), and for \(l\ge1\) we have \(2^{l-1}\le t\le2^{l+1}\) on the support of \(\chi_l\). We insert this sum with \(t=Th_\theta(y)\), where \(T=T_j\) and \(\theta=\theta_j\) in (b). For \(T<1/s_0\) the statement (a) is trivial, and so let \(T\ge1/s_0\).

Let \(l\ge1\) and \(s=2^{l-1}/T\le s_0\). With \(y=A_{\theta,s}w\) and \(H(w)=s^{-1}h_\theta(A_{\theta,s}w)\) we have \(Th_\theta(y)=2^{l-1}H(w)\), and so \(1\le H(w)\le4\) on the support of \(\chi_l(Th_\theta)\). There we have \(|w|\le R\), and \(|H'(w)|\ge1/R\), because \(H(w)\le\langle H'(w),w\rangle\). Now \(N\) partial integrations show that the integral with the factor \(\chi_l(Th_\theta)\) is \(O((2^l/T)^k\,2^{-lN})\) in (a). In (b) we have \(v=A_j^{-1}A_{\theta,s}w\) and \(|A_j^{-1}A_{\theta,s}|\le C2^l\). So there it is \(O(2^{l(r+d)-lN})\), where \(r\) is the degree of \(p\). The sum of the terms with \(2^{l-1}>s_0T\) contains only points with \(h_\theta\ge s_0\), where \(|h_\theta'|\) has a positive lower bound. It is \(O(T^{-N})\) in (a) and \(O(T^{(r+d)/2-N})\) in (b). In (a) the term with \(l=0\) is \(O(T^{-k})\), because \(Th_\theta\le2\) on its support. This proves (a).

Since \(Q(v)\ge c_3|v|^2\) for \(|v|\ge R\) and \(H_j\) is convex, the sets \(\{H_j\le2^{l+1}\}\) are for a fixed \(l\) contained in a ball that does not depend on \(j\). So the integral with the factor \(\chi_l(H_j)\) in (b) converges to the integral of \(\chi_l(Q)\,p\,e^{iQ}\), and by the estimates for large \(l\) the sum over \(l\) converges to the sum of these limits. All this is also true with \(e^{(i-\eps)H_j}\) and \(e^{(i-\eps)Q}\), \(0\le\eps\le1\), in place of \(e^{iH_j}\) and \(e^{iQ}\), and the estimates are uniform in \(\eps\). So the sum of the integrals of \(\chi_l(Q)\,p\,e^{(i-\eps)Q}\) is a continuous function of \(\eps\in[0,1]\), and for \(\eps>0\) it is the integral of \(p\,e^{(i-\eps)Q}\).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{t:type}(a)}]
Suppose that the estimate is not true. Since \(\hat\mu\) does not vanish identically in any ball, there are numbers \(T_j\to\infty\) and unit vectors \(\theta_j\) with \(|\hat\mu(T_j\theta_j+\eta)|\le T_j^{-j}\) for all \(\eta\in\RR^n\) with \(|\eta|\le1\). All derivatives of \(\hat\mu\) are bounded in \(\RR^n\). So by Landau's inequality between a function and its first two derivatives all derivatives of \(\hat\mu\) at the point \(T_j\theta_j\) are \(O(T_j^{-N})\) for every \(N\). This means that the integral of \(p(x)e^{-iT_j\langle x,\theta_j\rangle}\) over \(K\) is \(O(T_j^{-N})\) for every polynomial \(p\) on \(\RR^n\) and every \(N\), and this is uniform for all \(p\) of a given degree with bounded coefficients. By the divergence theorem the same is true for
\begin{equation}\label{e:allmoments}
\int_S\langle\nu,\theta_j\rangle\,p(x)\,e^{-iT_j\langle x,\theta_j\rangle}\,dS .
\end{equation}

Let \(L_j=L(\theta_j)\) be the width of \(K\) in the direction \(\theta_j\), let \(k\) be a positive integer, and let \(p_1\) be a polynomial on \(\theta_j^\perp\) with bounded coefficients. We take \(p(x)=L_j^{-k}\bigl(\langle x,\theta_j\rangle+b(-\theta_j)\bigr)^kp_1(y)\) in \eqref{e:allmoments}, where \(y\) is the orthogonal projection of \(x-x_{\theta_j}\) on \(\theta_j^\perp\). At the point \(x_{\theta_j}+y-h_{\theta_j}(y)\theta_j\) of \(S\) we have \(p(x)=(1-h_{\theta_j}(y)/L_j)^kp_1(y)\). At the point \(x_{-\theta_j}+y'+h_{-\theta_j}(y')\theta_j\) the first factors of \(p(x)\) are equal to \((h_{-\theta_j}(y')/L_j)^k\), and so by Lemma~\ref{l:limits}(a) the part of \(S\) near \(x_{-\theta_j}\) contributes \(O(T_j^{-k})\). The part of \(S\) outside of neighbourhoods of \(x_{\pm\theta_j}\) contributes \(O(T_j^{-N})\), since \(\theta_j\) and \(-\theta_j\) are not normals there. Hence
\[
\int a(y/\varrho_0)\,p_1(y)\,\bigl(1-h_{\theta_j}(y)/L_j\bigr)^k\,e^{iT_jh_{\theta_j}(y)}\,dy=O(T_j^{-k}) .
\]
Now let \(p\) be a polynomial on \(\RR^d\) of degree \(r\), and let \(A_j=A_{\theta_j,1/T_j}\). By Lemma~\ref{l:caps}(a) the coefficients of \(p_1(y)=T_j^{-r/2}p(A_j^{-1}y)\) are bounded, and \(|\det A_j|^{-1}=O(T_j^{d/2})\). With \(y=A_jv\) we see that the integral in Lemma~\ref{l:limits}(b) is \(O(T_j^{(r+d)/2-k})\). We choose \(k>\frac12(r+d)\). After passing to a subsequence we get a polynomial \(Q\) as in Lemma~\ref{l:caps}(c) with
\begin{equation}\label{e:allzero}
\lim_{\eps\to+0}\int p(v)\,e^{(i-\eps)Q(v)}\,dv=0\qquad\text{for all polynomials }p\text{ on }\RR^d .
\end{equation}

This is not possible. By \eqref{e:norms} we have \(Q((1+i\delta)v)=Q(v)+i\delta\langle Q'(v),v\rangle+O(\delta^2Q(v))\) for \(0\le\delta\le1\), and \(\langle Q'(v),v\rangle\ge Q(v)\), because \(Q\) is convex. So there is a number \(\delta_0>0\) with \(|e^{(i-\eps)Q((1+i\delta)v)}|\le e^{-(\eps+\delta/2)Q(v)}\) for \(0\le\delta\le\delta_0\) and \(0\le\eps\le1\). If we apply Cauchy's theorem in every ray, we get for \(\eps>0\) and \(w\in\CC^d\)
\[
\int e^{(i-\eps)Q(v)-i\langle v,w\rangle}\,dv=(1+i\delta_0)^d\int e^{(i-\eps)Q((1+i\delta_0)v)-i(1+i\delta_0)\langle v,w\rangle}\,dv .
\]
For \(\eps\to+0\) the right-hand side converges locally uniformly in \(w\in\CC^d\) to an entire function \(F(w)\). By \eqref{e:allzero} all derivatives of \(F\) vanish at \(0\). So \(F=0\). But for real \(w\) the left-hand side converges in the space of tempered distributions to the Fourier transform of \(e^{iQ}\), and this is not \(0\). This contradiction proves the estimate. The last statement follows as in the proof of Theorem~\ref{t:plane}.
\end{proof}

\subsection{An example with a boundary of class \texorpdfstring{\(C^\infty\)}{C-infinity}}

Let \(n\ge3\). The function
\[
g(x)=\int_0^{|x|}(|x|-r)\,e^{-1/r}\,dr\qquad(x\in\RR^d)
\]
is convex and of class \(C^\infty\), and all its derivatives vanish at \(0\). For \(0<|x|\le1\) the eigenvalues of \(D^2g(x)\) are at least \(c\,|x|\,e^{-1/|x|}\), and \(|\partial^\alpha g(x)|\le C_\alpha|x|^{-2|\alpha|}e^{-1/|x|}\) for all \(\alpha\).

\begin{lemma}\label{l:flat}
Let \(q,k\ge2\) be integers and \(\eps>0\). There are a point \(x_0\ne0\) with \(|x_0|<\eps\), a number \(r\in(0,\eps|x_0|)\) and a function \(w\in C_c^\infty(\RR^d)\) with support in the ball \(B=\{|x-x_0|\le r\}\) such that the derivatives of \(w\) of order at most \(k\) are bounded by \(\eps\), \(D^2(g+w)\) is positive definite in \(B\setminus\{x_0\}\), and
\[
g+w=\ell+s^{1-q}(g-\ell)^q\quad\text{near }x_0,\qquad\ell(x)=g(x_0)+\langle g'(x_0),x-x_0\rangle ,
\]
with a number \(s>0\).
\end{lemma}

\begin{proof}
Let \(x_0\) be small and \(r=\frac14|x_0|^2\). For \(x\in B\) the numbers \(1/|x|\) and \(1/|x_0|\) differ by less than \(1\). So the eigenvalues of \(D^2g\) in \(B\) are at least \(\lambda=c'|x_0|e^{-1/|x_0|}\) with some \(c'>0\), and \(u=g-\ell\ge\frac12\lambda|x-x_0|^2\) in \(B\). Let \(\vartheta\in C^\infty([0,\infty))\) be a convex function with \(\vartheta(t)=t^q\) for small \(t\), \(\vartheta'(t)>0\) for \(t>0\) and \(\vartheta(t)=t-\kappa\) for \(t\ge1\), where \(0<\kappa<1\), and let \(\chi_1\in C_c^\infty(\RR^d)\) be equal to \(1\) for \(|x|\le\frac12\) and to \(0\) for \(|x|\ge\frac34\). We set \(s=c''\lambda r^2\) with a small number \(c''>0\) and
\[
g+w=\ell+s\,\vartheta(u/s)+s\kappa\bigl(1-\chi_1((x-x_0)/r)\bigr)\qquad\text{in }B .
\]
If \(c''\le\frac18\), then \(u\ge s\) for \(|x-x_0|\ge\frac12r\), and so \(g+w=g-s\kappa\chi_1((x-x_0)/r)\) there. This is equal to \(g\) near the boundary of \(B\), and it has positive definite second derivatives if \(c''\) is small. For \(|x-x_0|\le\frac12r\) we have \(D^2(g+w)=\vartheta'(u/s)D^2g+s^{-1}\vartheta''(u/s)\,u'\otimes u'\), and this is positive definite for \(x\ne x_0\). The derivatives of \(w\) of order at most \(k\) are bounded by \(|x_0|^{-C}e^{-1/|x_0|}\) with a number \(C\) that depends only on \(q\), \(k\) and \(d\). This tends to \(0\) for \(x_0\to0\).
\end{proof}

For \(j\ge1\) let \(\gamma_j=1/(4j+10)\), and let \(q_j\ge(j+3)/(2\gamma_j)\) and \(N_j\ge2(j+2)/\gamma_j\) be integers. By Lemma~\ref{l:flat} there are points \(y_j\to0\), disjoint balls \(B_j\) with the centres \(y_j\) and functions \(w_j\in C_c^\infty(B_j)\) with the properties in the lemma for \(q=q_j\), such that the derivatives of \(w_j\) of order at most \(j+2\) are bounded by \(2^{-j}\). Then \(f_0=g+\sum_jw_j\) is a function of class \(C^\infty\), and \(D^2f_0(x)\) is positive definite for all \(x\) outside of the set \(\{0,y_1,y_2,\dots\}\). Let \(\ell_j(x)=g(y_j)+\langle g'(y_j),x-y_j\rangle\), and let \(r_j>0\) be a number such that the ball \(|x-y_j|\le2r_j\) is contained in \(B_j\) and \(f_0-\ell_j\) is there a constant multiple of \((g-\ell_j)^{q_j}\).

We choose numbers \(1<T_1<T_2<\cdots\) one after the other, each of them sufficiently large in comparison with \(n\), \(f_0\) and the earlier ones. Let
\[
\delta_j=T_j^{-\gamma_j},\qquad\eps_j=T_j^{-1+3\gamma_j},\qquad\tau_j=T_j\eps_j\delta_j^2=T_j^{\gamma_j} .
\]
Let \(H_j\) be the function in Lemma~\ref{l:ring} for \(N=N_j\) and \(\tau=\tau_j\), and let \(P_j(t)=H_j(t)-t\). We define
\[
f=f_0+\sum_{j\ge1}\eps_jF_j,\qquad F_j(x)=\tfrac12|v|^2a\bigl(\tfrac v{2r_j}\bigr)+\delta_j^2P_j\bigl(\tfrac12|v|^2/\delta_j^2\bigr),\quad v=x-y_j .
\]
If \(T_j\) is large, then the support of \(F_j\) is contained in the ball \(|v|\le2r_j\). By the proof of Lemma~\ref{l:ring} the derivatives of \(P_j\) of order \(i\) are \(O(\tau_j^i)\). So the derivatives of \(\eps_jF_j\) of order at most \(j+2\) are \(O(\eps_j\delta_j^{-j}\tau_j^{j+2})=O(T_j^{-1+(2j+5)\gamma_j})=O(T_j^{-1/2})\), and for large \(T_j\) they are bounded by \(2^{-j}\). Hence \(f\) is of class \(C^\infty\). For \(|v|\le r_j\) we have \(D^2F_j\ge\frac12\) by the proof of Lemma~\ref{l:regular}, and for \(r_j\le|v|\le2r_j\) the eigenvalues of \(D^2f_0\) have a positive lower bound. So \(D^2f(x)\) is positive definite for \(x\ne0\), and \(f\) is convex.

Let \(K_0=-K_0\) be a compact convex set with a boundary of class \(C^\infty\) that has positive curvature outside of the points \(\pm b_0\theta\), where \(\theta\) is the last unit vector of the basis, and that consists for \(|x'|<\varrho_1\) of the points with \(x_n=\pm(b_0-g(x'))\), for example a body of revolution. We may assume that all \(B_j\) are contained in the ball \(|x'|<\frac12\varrho_1\). We get \(K=-K\) from \(K_0\), if we replace \(g(x')\) by \(f(x')\) near \(b_0\theta\) and by \(f(-x')\) near \(-b_0\theta\). The boundary of \(K\) is of class \(C^\infty\), and it has positive curvature outside of \(\pm b_0\theta\).

\begin{proof}[Proof of Theorem~\textup{\ref{t:type}(b)}]
Let \(\xi=\xi_j+\eta\) with \(\xi_j=T_j(g'(y_j),1)\), \(\eta\in\RR^n\) and \(|\eta|\le2\log T_j\). We show that \(|\hat\mu(\xi)|\le T_j^{-j}\) for large \(j\), if the \(T_j\) are large enough. Then \eqref{e:realslowly} is not true for \(a=1\). The directions of the vectors \(\xi_j\) tend to \(\theta\). So as in the proof of Proposition~\ref{p:small} it is enough to show that
\[
I(\xi)=\int_{\RR^d}a_0(x)\,e^{i\xi_nf(x)-i\langle x,\xi'\rangle}\,dx=O(T_j^{-j-2}) ,
\]
where \(a_0\in C_c^\infty(\RR^d)\) is an even function that is \(1\) for \(|x|\le\frac12\varrho_1\) and \(0\) for \(|x|\ge\varrho_1\), and where the constant does not depend on \(T_j,T_{j+1},\dots\). Let \(v=x-y_j\) and \(\Phi=f-\ell_j\). Then \(\Phi\) is convex, \(\Phi\ge0\) and \(\Phi(y_j)=0\). Up to a constant the phase in \(I(\xi)\) is equal to \(\xi_n\Phi(x)-\langle v,\eta''\rangle\) with \(\eta''=\eta'-\eta_ng'(y_j)\). We write
\[
1=\chi\bigl(\tfrac12|v|^2/\delta_j^2\bigr)+\bigl(1-\chi\bigl(\tfrac12|v|^2/\delta_j^2\bigr)\bigr)\,a(v/r_j)+\bigl(1-a(v/r_j)\bigr)
\]
with the function \(\chi\) in Lemma~\ref{l:ring}, and we estimate the three parts of the integral.

In the first part we have \(\Phi(x)=\eps_j\delta_j^2H_j(\frac12|v|^2/\delta_j^2)+O(\delta_j^{2q_j})\). Since \(T_j\delta_j^{2q_j}\le T_j^{-j-2}\), we can omit the last term. With \(v=\delta_jy\) and \(t=\frac12|y|^2\) we get
\[
\delta_j^d\int\chi(t)\,e^{i\tau_jH_j(t)}\,e^{iU}\,dy,\qquad U=\eps_j\delta_j^2\eta_nH_j(t)-\delta_j\langle y,\eta''\rangle ,\qquad|U|\le T_j^{-\gamma_j/2} .
\]
As in the proof of Proposition~\ref{p:small} the Taylor polynomial of \(e^{iU}\) of degree \(N_j\) gives the integral \(0\), and the error is \(O(T_j^{-\gamma_jN_j/2})=O(T_j^{-j-2})\).

In the second part we have \(\Phi(x)=\frac12\eps_j|v|^2+c_j(g-\ell_j)^{q_j}\) with a constant \(c_j>0\). We use the functions \(\psi(v/\lambda)\) in the proof of Proposition~\ref{p:main} with the numbers \(\lambda=2^{-i}r_j\ge\delta_j\), \(i\ge0\). Let \(v=\lambda w\) with \(\frac14\le|w|\le1\), and let \(\sigma=\eps_j\lambda^2+\lambda^{2q_j}\). The functions \(\lambda^{-2}(g-\ell_j)(y_j+\lambda w)\) have a positive lower bound and bounds for all derivatives that do not depend on \(\lambda\). So \(\Psi(w)=\sigma^{-1}\Phi(y_j+\lambda w)\) has a positive lower bound and bounds for all derivatives that do not depend on \(\lambda\) and \(T_j\), and since \(\Psi(w)\le\langle\Psi'(w),w\rangle\), the same is true for \(|\Psi'|\). The phase is \(\xi_n\sigma\Psi(w)-\lambda\langle w,\eta''\rangle\), where \(\lambda|\eta''|/(T_j\sigma)\le|\eta''|/(T_j\eps_j\delta_j)=|\eta''|\,\delta_j/\tau_j\) is small. So \(M\) partial integrations give \(O((T_j\sigma)^{-M})\), and \(T_j\sigma\ge\tau_j(\lambda/\delta_j)^2\). The sum over \(\lambda\) is \(O(\tau_j^{-M})=O(T_j^{-\gamma_jM})\), and we take \(M\ge(j+2)/\gamma_j\).

In the third part we have \(|v|\ge\frac12r_j\). For \(|v|=\frac12r_j\) we have \(\Phi\ge f_0-\ell_j\), and this has a positive lower bound. Since \(\Phi\) is convex and \(\Phi(y_j)=0\), it follows that \(\Phi\) has the same lower bound for \(|v|\ge\frac12r_j\), and since \(\Phi(x)\le\langle\Phi'(x),v\rangle\), also \(|\Phi'|\) has a positive lower bound on the support of \(a_0\). It does not depend on \(T_j,T_{j+1},\dots\), and the same is true for the bounds of the derivatives of \(f\) of order at most \(j+3\) in this part. So \(j+2\) partial integrations give \(O(T_j^{-j-2})\).
\end{proof}

\section{Remarks}

(1) In all dimensions \(n\ge3\) there are examples of another kind, which have no smooth boundary: if \(K\) is the set in Theorem~\ref{t:example}(b), then the characteristic function of \(K\times[0,1]^{n-3}\) is not invertible either, because its Fourier transform is a product.

(2) We do not know a condition that is necessary and sufficient for all convex sets in \(\RR^n\), \(n\ge3\). For polyhedra the characteristic function is invertible \cite{BeDo73a}.

(3) In Theorem~\ref{t:type}(a) a ball around \(\xi\) is necessary. The contributions of the two points with the normals \(\pm\xi\) to \(\hat\mu(\xi)\) can cancel each other, and even the contribution of one of them can be too small: Fan and Liu \cite[Section~6]{FaLi26} constructed a convex surface of class \(C^\infty\) and of finite type in \(\RR^3\) and a sequence of frequencies for which it decreases faster than every power.

(4) In Lemma~\ref{l:ring} the term \(\tau^{-1/2}\varphi\) cannot be omitted, not even for \(N=1\). Suppose that \eqref{e:moments} is true for \(N=1\) with a function \(H=t+g\), where \(g\) is as in (a) of the lemma. The difference of the equations for \((m,k)=(1,0)\) and \((0,1)\) is \(\int\chi e^{i\tau H}g\,t^{\frac d2-1}\,dt=0\). But up to a smaller error \(i\tau\) times this integral is the change of the integral with \(m=k=0\) that is caused by \(g\), and it would have to cancel the main term \(\Gamma(\frac d2)(-i\tau)^{-d/2}\).

\section{Where the results come from}\label{s:origin}

The results of this paper were found by Claude Opus 5.6 (Anthropic) at effort max, during the work on the chapter on convolution equations in \cite[Chapter~8]{OCC} and afterwards. There were three runs, which did not see each other's work while they looked for a proof.

On 29 December 2026 the run that wrote the chapter proved that \(1_K\) is invertible for every convex set in the plane, and noted that it did not know the answer for \(n\ge3\). On the same day a second run, which had to check the chapter, found the proof of Theorem~\ref{t:plane} that is given here and the first convex sets for which \(1_K\) is not invertible, for \(n=3\) with a boundary of class \(C^2\) and positive curvature. It also outlined a set as in Theorem~\ref{t:type}(b) for \(n=3\). In the evening the first run proved the invertibility for boundaries of positive curvature and of class \(C^k\), \(k>\frac{n+1}2\); Gemini 4 Carbon (Google) at high effort derived this a second time. On 3 January 2027 the first run found the exact amounts of smoothness in Theorems~\ref{t:smooth} and~\ref{t:example} and wrote this paper. A third run, which read it, found Theorems~\ref{t:most} and~\ref{t:type}, and the first run derived them again. All statements of this paper were derived by at least two runs.

What goes beyond the literature in this paper has not yet been reviewed and understood in full by a human reader.


\begin{thebibliography}{99}
\bibitem{BeDo73} C.~A. Berenstein and M.~A. Dostal, \emph{Some remarks on convolution equations}, Ann. Inst. Fourier (Grenoble) 23 (1973), no.~1, 55--74.
\bibitem{BeDo73a} C.~A. Berenstein and M.~A. Dostal, \emph{On convolution equations I}, L'analyse harmonique dans le domaine complexe, Lecture Notes in Math.~336, Springer, 1973, pp.~79--94.
\bibitem{BeDo74} C.~A. Berenstein and M.~A. Dostal, \emph{A lower estimate for exponential sums}, Bull. Amer. Math. Soc. 80 (1974), 687--691.
\bibitem{BeDo75} C.~A. Berenstein and M.~A. Dostal, \emph{On a property of indicators of smooth convex bodies}, Michigan Math. J. 22 (1975), 237--246.
\bibitem{BCT26} L.~Brandolini, L.~Colzani and G.~Travaglini, \emph{Irregularities of distribution and Fourier transforms of multi-dimensional convex bodies}, Proc. Amer. Math. Soc. (2026), \href{https://doi.org/10.1090/proc/17972}{doi:10.1090/proc/17972}; \href{https://arxiv.org/abs/2503.00973}{arXiv:2503.00973}, Theorem~10.
\bibitem{BrTr22} L.~Brandolini and G.~Travaglini, \emph{Irregularities of distribution and geometry of planar convex sets}, Adv. Math. 396 (2022), 108162.
\bibitem{BNW88} J.~Bruna, A.~Nagel and S.~Wainger, \emph{Convex hypersurfaces and Fourier transforms}, Ann. of Math. (2) 127 (1988), 333--365.
\bibitem{Ehr60} L.~Ehrenpreis, \emph{Solution of some problems of division. Part IV. Invertible and elliptic operators}, Amer. J. Math. 82 (1960), 522--588.
\bibitem{FaLi26} S.~Fan and B.~Liu, \emph{Lower bounds for parameter-dependent oscillatory integrals and Fourier frames on hypersurfaces}, \href{https://arxiv.org/abs/2610.04799}{arXiv:2610.04799}, 2026.
\bibitem{Gru79} O.~von Grudzinski, \emph{Examples of solvable and nonsolvable convolution equations in \(\mathcal K_p'\), \(p\ge1\)}, Pacific J. Math. 80 (1979), 561--574.
\bibitem{Hor62} L.~H\"ormander, \emph{On the range of convolution operators}, Ann. of Math. (2) 76 (1962), 148--170.
\bibitem{HorI} L.~H\"ormander, \emph{The Analysis of Linear Partial Differential Operators I}, 2nd ed., Springer, 1990.
\bibitem{HorII} L.~H\"ormander, \emph{The Analysis of Linear Partial Differential Operators II}, Springer, 1983.
\bibitem{OCC} Claude Opus 5.6 (Anthropic) and GPT-6 Astra (OpenAI), \emph{Operators with Constant Coefficients}, book of the reference \emph{Linear partial differential equations and microlocal analysis}, 30 December 2026, \url{https://kokunoyumeto.github.io/microlocal-analysis-reference/}.
\bibitem{OkYa24} Y.~Okada and H.~Yamane, \emph{Asymptotic expansions of finite Hankel transforms and the surjectivity of convolution operators}, SIGMA 20 (2024), 042, 11~pages.
\bibitem{Pod04} A.~N. Podkorytov, \emph{What is it possible to say about an asymptotic of the Fourier transform of the characteristic function of a two-dimensional convex body with nonsmooth boundary?}, Fourier analysis and convexity, Birkh\"auser, 2004, pp.~209--215.
\bibitem{Ran69} B.~Randol, \emph{On the asymptotic behavior of the Fourier transform of the indicator function of a convex set}, Trans. Amer. Math. Soc. 139 (1969), 279--285.
\bibitem{Sve71} I.~Svensson, \emph{Estimates for the Fourier transform of the characteristic function of a convex set}, Ark. Mat. 9 (1971), 11--22.
\end{thebibliography}
\end{document}